\documentclass[11pt]{article}
\usepackage[a4paper,left=30mm,right=30mm,top=28mm,bottom=29mm]{geometry}
\usepackage[cmex10]{amsmath}
\usepackage{amssymb,amsthm,microtype}
\usepackage[hidelinks,pdfauthor={Alon Schejter},pdftitle={The volume product of complex zonoids}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\M}{\mathcal P}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\dd}{\,d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title{The volume product of complex zonoids}
\author{Alon Schejter\\[3pt]\small Technion -- Israel Institute of Technology}
\date{}
\begin{document}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\maketitle
\begin{abstract}
We prove that the polydisc minimizes the volume product among complex
zonoids in $\C^n$, with equality precisely for its invertible complex-linear
images. In particular, the sharp lower bound for a spanning Minkowski sum
of complex discs is $(2\pi^2)^n/(2n)!$. We obtain a quantitative estimate
in terms of the generating measure and deduce a stability result for
near minimizers. The proof compares two changes of variables from the
same Gaussian measure. A lower bound for the two Jacobians compensates
for the error of projecting one of the maps onto a subspace.
The computer-assisted part verifies seven scalar bounds independent
of the dimension and the number of summands.
\end{abstract}

\section{Introduction}

For an origin-symmetric convex body $K\subset\R^d$, write
\[
 K^\circ=\{y:\langle x,y\rangle\le1\text{ for all }x\in K\},
 \qquad \M(K)=|K|\,|K^\circ|.
\]
Here $|\cdot|$ denotes Lebesgue volume in the ambient space. An invertible
linear map multiplies the two volumes by reciprocal factors. In 1939
Mahler \cite{Mahler} conjectured that
\[
 \M(K)\ge \M([-1,1]^d)=\frac{4^d}{d!}.
\]
The cube and its polar are two members of a larger family with this
volume product. Starting with symmetric intervals and taking successive Cartesian
products and polars gives the Hanner polytopes \cite{Hanner}.
In the general form of Mahler's conjecture one takes the polar
about the Santal\'o point and the proposed minimizer is a simplex.
Recent preprints \cite{Sym,Gen} give proofs of both conjectures,
including the characterization of the symmetric minimizers as
linear images of Hanner polytopes.

For real zonoids the equality statement is more restrictive.
A real zonotope is a Minkowski sum of segments, and a zonoid is a
Hausdorff limit of zonotopes. Reisner \cite{R1,R2} proved the symmetric
Mahler inequality in this class and showed that only parallelotopes
attain equality. See also Gordon, Meyer and Reisner \cite{GMR}.
Our purpose is to prove the complex counterpart of this result.

\subsection{From segments to discs}

The unit balls of complex norms on $\C^n$ are precisely the convex bodies
in $\R^{2n}$ invariant under $z\mapsto e^{i\theta}z$ for every $\theta$.
We call them \emph{complex convex bodies}. The same angle acts on all
coordinates. For such a body the support function and polar are given by
\[
 h_K(y)=\max_{z\in K}\Re(y^*z)=\max_{z\in K}|y^*z|,
 \qquad K^\circ=\{y:h_K(y)\le1\}.
\]
Thus real polarity agrees with duality of complex norms. We use real
$2n$-dimensional volume throughout $\C^n$.

The complex analogue of the interval $[-1,1]$ is the closed unit disc
$\D\subset\C$. Replacing intervals by discs takes the cube to the
polydisc and the cross-polytope to the complex $\ell_1$ ball. These
analogies extend to extremal problems. For example, in the complex
counterpart of Ball's cube slicing theorem \cite{Ball}, Oleszkiewicz
and Pe{\l}czy\'nski \cite{OP} showed that a largest complex hyperplane
section of $\D^n$ is given by $z_1=z_2$ when $n\ge2$.

Replacing segments by discs in the definition of a zonotope gives a
\emph{complex zonotope}
\[
 K=\D v_1+\cdots+\D v_m
   =\left\{\sum_{i=1}^m z_i v_i: |z_i|\le1\right\}.
\]
A \emph{complex zonoid} is a Hausdorff limit of such sums. We consider
only full-dimensional bodies, centered at the origin. Rotem, Schejter
and Slomka \cite[Theorems 1.3, 1.4 and 1.10]{RSS} showed that within
this class the polydisc maximizes both the illumination number and its
fractional counterpart. The maxima are $2^{n+1}-1$ and $2^n$, respectively,
and each determines the polydisc up to a complex-linear isomorphism.
We prove that precisely the same bodies minimize the volume product.

\begin{theorem}\label{main}
Every complex zonoid $K\subset\C^n$ satisfies
\begin{equation}\label{mahler}
 \M(K)\ge \M(\D^n)=\frac{(2\pi^2)^n}{(2n)!}.
\end{equation}
Equality holds if and only if $K=A\D^n$ for some $A\in\mathrm{GL}_n(\C)$.
\end{theorem}

Since $\M(K^\circ)=\M(K)$, the theorem also applies to polars of complex
zonoids. In particular, it gives the sharp bound for the unit balls of
complex subspaces of $\ell_1^m$. Indeed the polar of the displayed sum
is defined by $\sum_i|v_i^*y|\le1$, and every injective complex-linear
map into $\C^m$ can be written as $y\mapsto(v_i^*y)_i$.

Complex zonoids are exactly the real zonoids invariant under common
complex rotations. Each disc is a real zonoid, as is seen by approximating
the integral
\[
 \frac1{2\pi}\int_0^{2\pi}|\Re(e^{i\theta}y^*v)|\dd\theta
       =\frac2\pi |y^*v|
\]
by finite sums. Conversely, averaging the support functions of real
zonotopes converging to a rotation-invariant body gives, by the same
identity, complex zonotopes converging to that body, since averaging
preserves uniform convergence on the sphere. Reisner's theorem
in dimension $2n$ therefore applies, but the right side of
\eqref{mahler} is larger by a factor of $(\pi^2/8)^n$.

\subsection{The question for complex convex bodies}

Does \eqref{mahler} hold for every complex convex body? We refer to
this proposed inequality as the complex Mahler conjecture. To see the
value of the constant, observe that layer integration gives
\begin{equation}\label{polar}
 I(K):=\int_{\C^n}e^{-h_K(y)}\dd y=(2n)!\,|K^\circ|.
\end{equation}
For $\D^n$ the integral factors into $n$ copies of
$\int_{\C} e^{-|z|}\dd z=2\pi$. More generally, $(2n)!\M(K)$ is
multiplicative under Cartesian products and invariant under polarity.
Consequently every complex Hanner body, obtained from discs by these two
operations, has the value in \eqref{mahler} (see also \cite{Sch} for
this family). Thus the equality statement of Theorem~\ref{main} is
specific to zonoids.

There is an important case in which the proposed inequality is already
known. Invariance under \emph{independent} rotations of the coordinates
means that
\[
 K=\{z\in\C^n:(|z_1|,\ldots,|z_n|)\in L\}
\]
for an unconditional convex body $L\subset\R^n$. The inequality of
Saint Raymond for $L$-sums \cite{SR}, in the form recorded in
\cite[Section 7]{BF}, gives
$(2n)!\M(K)\ge(2!\M(\D))^n$. The distinction between the two
symmetry assumptions persists under changes of basis. For example,
\[
 K=\D e_1+\D e_2+\D(e_1+e_2)\subset\C^2
\]
has support function $|y_1|+|y_2|+|y_1+y_2|$. Its set of
nondifferentiability is the union of three distinct complex lines,
and this remains true after any complex-linear isomorphism. If $K$
were invariant under independent rotations in some coordinates, the
connected group of such rotations would preserve each of the three
lines in the corresponding dual coordinates. Only the two coordinate
lines have this property. Thus even this three-disc sum lies outside
the preceding application of Saint Raymond's theorem.

\subsection{Method and stability}

There is a natural normalization of a complex zonotope in which
Huang and He \cite[Theorems 1 and 2, $p=1$]{HH} give the sharp estimates
\[
 |K|\ge |\D^n|,\qquad |K^\circ|\le |(\D^n)^\circ|.
\]
For the volume product one must compare the increase in the first
volume with the decrease in the second. We use two radial transports
in the spirit of Barthe's proof of the reverse Brascamp--Lieb inequality
\cite{Barthe}. Both changes of variables give lower bounds. The price
of doing this for the polar is an error involving an orthogonal
projection. We retain a positive remainder in each logarithmic
Jacobian and compare their sum to this error by expanding the maps in
Gaussian orthogonal polynomials. The comparison reduces to seven
bounds on real numbers, verified by integer interval arithmetic in
Appendix~\ref{cert}.

Write $\delta(K)=\log(\M(K)/\M(\D^n))$. The argument also controls
how closely a near minimizer can be approximated by a linear image of
the polydisc.

\begin{corollary}\label{stable}
Let $K$ be a complex zonoid in $\C^n$ and put
\[
 \eta=(1+\sqrt n)\sqrt{1000\,\delta(K)/3}.
\]
If $\eta<1$, there exists an invertible complex-linear map $A$ such that
\[
 (1-\eta)K\subseteq A\D^n\subseteq (1+\eta)K .
\]
\end{corollary}

\section{Normalization and the two changes of variables}\label{sec:trans}

Let $K=\sum_i\D v_i$ with nonzero generators spanning $\C^n$. A
complex-linear change of variables puts $K$ in the form
\begin{equation}\label{frame}
 K=\sum_{i=1}^m c_i\D u_i,\qquad
 \|u_i\|=1,\quad c_i>0,\qquad \sum_i c_i u_i u_i^*=I_n .
\end{equation}
This is the complex analogue of the $L_1$ normalization of Lewis
\cite{Lewis}. For completeness, minimize $\sum_i\|Av_i\|$ subject
to $|\det A|=1$. Since the $v_i$ span, the sublevel sets are bounded,
and the minimum is attained. Varying a minimizer on the left by
$\exp(sH)$ for each traceless Hermitian $H$ shows that
$\sum_i (Av_i)(Av_i)^*/\|Av_i\|$ is scalar. A common dilation makes
this scalar one. Taking $c_i=\|Av_i\|$ and $u_i=Av_i/c_i$ after the
dilation gives \eqref{frame}.

For $p_{ij}=|u_i^*u_j|^2$ put
\[
 D_k=\sum_{i,j}c_i c_j p_{ij}(1-p_{ij}^k)\quad(k\ge1),\qquad D=D_1.
\]
By \eqref{frame}, $\sum_i c_i=n$ and $\sum_j c_j p_{ij}=1$.
We shall prove the following estimate for finite sums.

\begin{proposition}\label{quant}
For every representation \eqref{frame},
\[
 \delta(K)\ge \frac3{1000}D .
\]
\end{proposition}

If $D=0$, every two generator lines coincide or are orthogonal.
There are then $n$ distinct lines, each carrying total weight one
by \eqref{frame}. In this case $K$ is a unitary image of $\D^n$.
For $D>0$ define
\begin{equation}\label{q}
 q=\frac{D_2-D}{D}=\frac1D\sum_{i,j}c_i c_jp_{ij}^2(1-p_{ij})\in[0,1].
\end{equation}
The elementary bounds $1+p\le 1+\cdots+p^{k-1}\le 1+(k-1)p$
for $k\ge2$ and $0\le p\le1$ give
\begin{equation}\label{dk}
 D_k\ge D(1+q)\quad(k\ge2),\qquad
 D_k\le D(1-q+kq)\quad(k\ge1).
\end{equation}
We will use the lower bound for the Jacobians and the upper bound
for the projection error.

\subsection{The radial maps}

Give $\C^m$ the inner product $\sum_i c_i\overline{z_i}w_i$. By
\eqref{frame} the map $Uy=(u_i^*y)_i$ is an isometry, with
$U^*w=\sum_i c_i w_i u_i$. Put $P=UU^*$ and $Q=I-P$. Thus
$K=U^*(\D^m)$ and $h_K(y)=\sum_i c_i|(Uy)_i|$.
Let $g$ have density $\pi^{-n}e^{-\|g\|^2}$ on $\C^n$ and set $z=Ug$.
Each $z_i$ is a standard complex Gaussian, and
$\E z_i\overline{z_j}=u_i^*u_j$.

For $x\ge0$ let $t=t(x)$ be the unique nonnegative solution of
\begin{equation}\label{t}
 x=t-\log(1+t).
\end{equation}
With $x=|w|^2$, define
\[
 S(w)=B(x)w,\qquad T(w)=A(x)w,\qquad
 B(x)=\sqrt{\frac{1-e^{-x}}x},\quad A(x)=\frac{t(x)}{\sqrt x}.
\]
Use the continuous extensions at zero. Since $|z_i|^2$ is exponential
of mean one and $e^{-x}=(1+t)e^{-t}$, the laws of $S(z_i)$ and
$T(z_i)$ are uniform measure of mass one on $\D$ and the measure
with density $e^{-|w|}/(2\pi)$ on $\C$, respectively. The tangential
and radial eigenvalues of their real derivatives are, in this order,
\begin{equation}\label{eigs}
 DS:\ \left(B,\frac{e^{-x}}B\right),\qquad
 DT:\ \left(A,\frac{2(1+t)}A\right).
\end{equation}
Indeed $dx/dt=t/(1+t)$. At zero $t(r^2)=\sqrt2\,r+2r^2/3+O(r^3)$
as $r\downarrow0$, so both maps are continuously differentiable with
positive definite derivatives everywhere.

\subsection{The comparison}

We apply $F\in\{S,T\}$ coordinatewise on $\C^m$ and set
\[
 M_F=\diag(DF(z_1),\ldots,DF(z_m)),\qquad
 J_F=\log\det(U^*M_FU)-\tr(P\log M_F).
\]
Here and below, determinants and traces involving real derivatives
are taken on the underlying real Euclidean spaces. Define
\[
 \mathcal E=\E\sum_i c_i\bigl(|(PT(z))_i|-|T(z_i)|\bigr).
\]

\begin{lemma}\label{comparison}
We have $\delta(K)\ge \E(J_S+J_T)-\mathcal E$.
\end{lemma}

\begin{proof}
The map $y\mapsto U^*F(Uy)$ is injective, since its derivative is
positive definite and one can integrate along a segment. For $S$ the
image lies in $K$. For $T$ we restrict the integral in \eqref{polar}
to the image. Changing variables and applying Jensen's inequality to
the logarithm gives
\begin{align*}
 \log\frac{|K|}{\pi^n}
 &\ge \E\bigl[\|g\|^2+\log\det(U^*M_SU)\bigr],\\
 \log\frac{I(K)}{(2\pi)^n}
 &\ge \E\bigl[\|g\|^2+\log\det(U^*M_TU)
        -h_K(U^*T(z))\bigr]-n\log2 .
\end{align*}
The diagonal blocks of $P$ are $c_i I_2$. By \eqref{eigs} the trace
terms subtracted in $J_S,J_T$ are, respectively,
\[
 -\sum_i c_i|z_i|^2,\qquad
 \sum_i c_i\bigl(\log2+|T(z_i)|-|z_i|^2\bigr).
\]
Now $\sum_i c_i |z_i|^2=\|g\|^2$ and
$h_K(U^*T(z))=\sum_i c_i|(PT(z))_i|$. Adding the two inequalities
proves the claim. All terms are integrable. Indeed $t(x)=O(1+x)$,
and the eigenvalues of a compression lie between the extreme
eigenvalues of the original matrix, whose logarithms in \eqref{eigs}
are $O(1+x)$ in absolute value.
\end{proof}

\section{A lower bound for the Jacobians}\label{sec:det}

Put $\phi(s)=|s|-1+e^{-|s|}$. There is a map $H$ into the real Hilbert
space $\mathcal H=L^2(\R)$ satisfying
\begin{equation}\label{phi}
 \|H(a)-H(b)\|^2=\phi(a-b)\le (a-b)^2/2 .
\end{equation}
Indeed take $f_s(v)=\sqrt2 e^{v-s}\mathbf 1_{\{v\le s\}}$ and
$H(a)=2^{-1/2}\int_0^a f_s\dd s$. The identity follows by integrating
$\langle f_s,f_t\rangle=e^{-|s-t|}$.

For a positive definite real symmetric matrix $M$, write $Y=H(\log M)$
by spectral calculus. Thus if $M=\sum_\lambda\lambda E_\lambda$,
then $Y=\sum_\lambda H(\log\lambda)E_\lambda$ has entries in
$\mathcal H$. The squared Hilbert--Schmidt norm of such a matrix
is the sum of the squared norms of its entries in orthonormal coordinates.

\begin{lemma}\label{compression}
For every real isometry $U$, with $P=UU^*$ and $Q=I-P$,
\[
 \log\det(U^*MU)-\tr(P\log M)\ge\|QYP\|_{\HS}^2 .
\]
\end{lemma}

\begin{proof}
Choose an orthonormal eigenbasis of the compression of $M$ to the
range of $P$. For one of these vectors $v$, let $\E_v$ denote expectation
with respect to the probabilities $\|E_\lambda v\|^2$ and set
$b=\E_v\lambda$. The contribution of $v$ to the left side is
\begin{align*}
 \log b-\E_v\log\lambda
 &=\E_v\big[\lambda/b-1-\log(\lambda/b)\big]\\
 &\ge \E_v\phi(\log\lambda-\log b)\\
 &=\|Yv-H(\log b)v\|^2\ge\|QYv\|^2.
\end{align*}
The first inequality uses $e^s-e^{-s}\ge 2s$ for $s\ge0$. The last
one follows by projecting in the vector index, since $Qv=0$.
Summing over $v$ proves the lemma.
\end{proof}

For a square-integrable function $f$ of a Gaussian vector, denote by
$f_{[j]}$ the orthogonal projection onto the polynomials of total
degree at most $j$ orthogonal to all lower degrees. We use the same
notation for Hilbert space valued functions. For jointly standard
complex Gaussians $Z,W$ with $\E Z\overline W=\rho\in[0,1]$ and
$\E ZW=0$, one has
\begin{equation}\label{mehler}
 \tfrac12\E\|f(Z)-f(W)\|^2
       =\sum_{j\ge1}(1-\rho^j)\|f_{[j]}\|_2^2 .
\end{equation}
In fact, after scaling the real and imaginary parts to variance one,
the Hermite generating functions $e^{a\cdot X-\|a\|^2/2}$ and
$e^{b\cdot Y-\|b\|^2/2}$ have product expectation $e^{\rho a\cdot b}$.
Comparison of coefficients gives orthogonality across degrees and
the factor $\rho^j$ on degree $j$. Polynomial density and expansion
in an orthonormal basis give \eqref{mehler}.

For $F=S,T$ put $Y_F(w)=H(\log DF(w))$. These matrix fields are even
and square-integrable by \eqref{phi} and \eqref{eigs}. Define
\begin{equation}\label{Cdef}
 C_s=\sum_{F=S,T}\ \sum_{k\ge 1+s}\|(Y_F)_{[2k]}\|_2^2,\qquad s=0,1.
\end{equation}

\begin{proposition}\label{gain}
If $D>0$, then $\E(J_S+J_T)\ge D(C_0+qC_1)$.
\end{proposition}

\begin{proof}
In unweighted orthonormal coordinates $P_{ij}$ is multiplication by
$\sqrt{c_i c_j}\,u_i^*u_j$. For $p_{ij}>0$ write $R_{ij}$ for the
rotation given by $(u_i^*u_j)/|u_i^*u_j|$ and take $R_{ij}=I_2$
otherwise. With $Y=\diag(Y_F(z_i))$, symmetry gives
\begin{align*}
 \|QYP\|_{\HS}^2
 &=\tfrac12\|YP-PY\|_{\HS}^2\\
 &=\tfrac12\sum_{i,j} c_ic_j p_{ij}
   \|Y_F(z_i)-R_{ij}Y_F(z_j)R_{ij}^*\|_{\HS}^2.
\end{align*}
The first equality follows from the two off-diagonal blocks relative
to $P$ and $Q$, componentwise in $\mathcal H$. By rotation equivariance
the conjugated block is $Y_F(R_{ij}z_j)$. The pair $z_i,R_{ij}z_j$
has real correlation $\sqrt{p_{ij}}$. Hence Lemma~\ref{compression}
and \eqref{mehler} yield
\[
 \E J_F\ge\sum_{k\ge1} D_k \|(Y_F)_{[2k]}\|_2^2 .
\]
Apply \eqref{dk} and sum over the two maps.
\end{proof}

\section{The projection error}\label{sec:proj}

Use the generalized Laguerre polynomials and the numbers
\[
 L_k^\alpha(x)=\sum_{j=0}^k(-1)^j\binom{k+\alpha}{k-j}\frac{x^j}{j!},
 \qquad h_k=4^{-k}\binom{2k}{k}.
\]
We use the standard orthogonality relations, Rodrigues formula and generating
function in \cite[Sections 18.3, 18.5 and 18.12]{DLMF}. For the standard
complex Gaussian law the functions
\[
 \psi_k(w)=\frac{wL_k^1(|w|^2)}{\sqrt{k+1}},\quad k\ge0,
\]
form an orthonormal basis of the subspace of functions satisfying
$f(e^{i\theta}w)=e^{i\theta}f(w)$. Each belongs to pure degree $2k+1$.
Indeed, the polynomials in this angular mode are $w$ times polynomials
in $|w|^2$, and their radial inner product has weight $xe^{-x}$.
The assertion follows by orthogonality and density. Write
\begin{equation}\label{expansions}
 T=\sum_{k\ge0} a_k\psi_k,\qquad
 \frac{w}{|w|}=\sum_{k\ge0} b_k\psi_k .
\end{equation}
Both sequences are real. Integrating the Laguerre generating function
against $x^{1/2}e^{-x}\dd x$ gives
$\sum_{k\ge0}\sqrt{k+1}\,b_k s^k=\Gamma(3/2)(1-s)^{-1/2}$.
In particular $b_k=\sqrt\pi\,h_k/(2\sqrt{k+1})$.

Put $r_k=Q(\psi_k(z_i))_{i=1}^m$. Since $z=Ug$, $r_0=0$.
For $k\ge1$ the weighted norm satisfies
\begin{equation}\label{rk}
 \E\|r_k\|^2=n-\sum_{i,j}c_i c_j p_{ij}^{k+1}=D_k .
\end{equation}
Indeed $\E\sum_i c_i|\psi_k(z_i)|^2=n$. For the part in the range of
$P$, use $z_i,R_{ij}z_j$ as in Proposition~\ref{gain}. The correlation
of the corresponding $\psi_k$ is $p_{ij}^{k+1/2}$ and the remaining
factor from $P$ is $\sqrt{p_{ij}}$. Distinct degrees are orthogonal
even after projection.

We record two estimates proved in Section~\ref{sec:scalar} and
Appendix~\ref{cert}. The first controls the singular weight that
occurs in the second-order term of the projection error.

\begin{lemma}\label{weight}
Let $f,g$ be complex-valued polynomials in a standard complex Gaussian
vector, of pure real degrees $j,j+2d$, respectively, where $d\ge0$ is an integer.
If $Z$ is any unit complex coordinate of that vector, then
\[
 \left|\E\frac{\overline f g}{t(|Z|^2)}\right|
 \le \|f\|_2\|g\|_2
 \begin{cases}
 1,&d=0,\\
 \sqrt{\pi/2}\,h_d,&d\ge1 .
 \end{cases}
\]
\end{lemma}

\begin{lemma}\label{coeff}
For $k\ge1$ one has $|a_k|\le\alpha_k$, where
\[
 \alpha_1=0.3857,\quad \alpha_2=0.0700,\quad \alpha_3=0.0295,\qquad
 \alpha_k=\frac1{k^2}\left(\frac14+\frac{15}{64(2k-3)}\right)
 \quad(k\ge4).
\]
\end{lemma}

All terminating decimals denote exact rational numbers.
Define $\beta_k=0.887h_k/\sqrt{k+1}$ and $d_k=\sqrt k\,\alpha_k$.
Thus $b_k\le\beta_k$ and $\sqrt{\pi/2}<1.254$. For $s=0,1$ let
\begin{align}
 W_s={}&\sum_{k\ge1} k^s\left(\alpha_k\beta_k+\tfrac12\alpha_k^2\right)
 \notag\\
 &+1.254\sum_{k>l\ge1} h_{k-l}\,d_k d_l
                \frac{k^{s-1}+l^{s-1}}{2}. \label{Wdef}
\end{align}
Both sums converge since $\sum d_k<\infty$ and $h_k\le1$.

\begin{proposition}\label{cost}
For $D>0$, $\mathcal E\le D\big((1-q)W_0+qW_1\big)$.
\end{proposition}

\begin{proof}
Let $r=QT(z)=\sum_{k\ge1}a_k r_k$. For $v\ne0$, concavity of the
square root gives
\[
 |v-w|-|v|\le-\frac{\Re(\overline v w)}{|v|}
                  +\frac{|w|^2}{2|v|}.
\]
Apply this with $v=T(z_i)$ and $w=(r)_i$. Since $T$ preserves the argument, the linear term
after averaging is $-\sum_{k\ge1}a_k b_kD_k$ by \eqref{expansions},
self-adjointness of $Q$ and \eqref{rk}.

For the quadratic term apply Lemma~\ref{weight} to the $i$th
coordinates of $r_k,r_l$ with $Z=z_i$. These coordinates are of
pure degrees $2k+1,2l+1$ as functions of $g$. Summing over $i$ with
Cauchy--Schwarz and using \eqref{rk} gives
\begin{align*}
 \mathcal E
 &\le\sum_{k\ge1} \left(|a_k|b_k+\tfrac12a_k^2\right)D_k\\
 &\qquad+\sqrt{\pi/2}\sum_{k>l\ge1} h_{k-l}|a_k a_l|\sqrt{D_kD_l}.
\end{align*}
For the weighted square this argument first applies to finite
partial sums. They converge in $L^2$, so Fatou's lemma along an
almost surely convergent subsequence gives the asserted upper bound.

By the arithmetic-geometric mean inequality and \eqref{dk},
\[
 \sqrt{D_kD_l}\le\frac{\sqrt{kl}}2\left(\frac{D_k}k+\frac{D_l}l\right)
 \le D\sqrt{kl}\left(q+(1-q)\frac{k^{-1}+l^{-1}}2\right).
\]
Inserting this and the bound on $D_k$ into the preceding estimate
gives \eqref{Wdef} with the claimed weights.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{quant}]
The case $D=0$ was dealt with in Section~\ref{sec:trans}.
Appendix~\ref{cert} proves that
\begin{equation}\label{four}
 C_0>0.296,\qquad C_1>0.063,\qquad W_0<0.266,\qquad W_1<0.356 .
\end{equation}
By Lemma~\ref{comparison} and Propositions~\ref{gain} and~\ref{cost},
\begin{align*}
 \frac{\delta(K)}D
 &\ge (1-q)(C_0-W_0)+q(C_0+C_1-W_1)\\
 &\ge 0.030(1-q)+0.003q\ge0.003 . \qedhere
\end{align*}
\end{proof}

\section{Two estimates for the radial transport}\label{sec:scalar}

Both estimates in Section~\ref{sec:proj} follow from integral
representations of $1/t(x)$ and $A(x)$. The first representation
will allow a comparison of individual matrix entries, for which
a pointwise bound on $1/t$ alone would not suffice.

\subsection{Integral representations}

We first continue the solution of \eqref{t} analytically to $\C\setminus(-\infty,0]$. For $\zeta=s+iy$, $y>0$, set
\[
 b=y+\theta,\qquad t=b\cot\theta-1+ib,\qquad 0<\theta<\pi .
\]
The real part of $t-\log(1+t)$ is $b\cot\theta-1-\log(b/\sin\theta)$. Its derivative is $-b-(b\cot\theta-1)^2/b<0$ and its limits as $\theta$ increases from zero to $\pi$ are $+\infty,-\infty$. This proves existence and uniqueness with $\Im t>0$ using the principal logarithm, and holomorphy follows by the inverse function theorem. On the positive axis it extends to the positive solution by local inversion, and reflection supplies the lower half-plane. We have $|1+t|\ge1$, so the equation implies $t=\zeta+O(\log(2+|\zeta|))$ at infinity. Near zero, local inversion in the variable $\sqrt\zeta$ gives $t=\sqrt{2\zeta}+2\zeta/3+O(|\zeta|^{3/2})$. This branch agrees with the positive solution and hence with the continuation on the slit plane.

On $\zeta=-r+i0$, $r>0$, write $t=-u+ib$. Then
\[
 0<b<\pi,\qquad u=1-b\cot b,\qquad r=u+v,\qquad v=\log(b/\sin b).
\]
Here $b$ is uniquely determined by $r$, since $dr/db=b+u^2/b$
and $r$ increases from zero to infinity.
The imaginary parts of $1/t$ and $(t/\sqrt\zeta-\sqrt2)/\zeta$ on
the upper edge are $-b/(u^2+b^2)$ and $-u/r^{3/2}$, respectively.
Cauchy's formula around the slit for $1/t(\zeta)$ and $(t(\zeta)/\sqrt\zeta-\sqrt2)/\zeta$ gives, for $x>0$,
\begin{equation}\label{stieltjes}
 \frac1{t(x)}=\frac1\pi\int_0^\infty\frac{b}{u^2+b^2}\frac{\dd r}{x+r},
 \qquad A(x)=\sqrt2+\frac1\pi\int_0^\infty\frac{x}{x+r}\frac{u}{r^{3/2}}\dd r .
\end{equation}
The small and large circular integrals vanish, since the functions are $O(|\zeta|^{-1/2})$ at zero and at infinity. Since $v=\log|1+t|\le (|1+t|^2-1)/2$, we have $2r\le u^2+b^2$. Consequently $b/(u^2+b^2)\le1/\sqrt{2r}$. Replacing this density by $1/\sqrt{2r}$ gives $1/\sqrt{2x}$, since $\int_0^\infty r^{-1/2}(x+r)^{-1}\dd r=\pi/\sqrt x$. Thus both $1/t(x)$ and $1/\sqrt{2x}-1/t(x)$ are positive mixtures of $e^{-sx}$, by writing $1/(x+r)=\int_0^\infty e^{-s(x+r)}\dd s$.

\subsection{The Laguerre coefficients}

\begin{proof}[Proof of Lemma~\ref{coeff}]
The first three bounds are verified in Appendix~\ref{cert}.
For the tail we need an upper bound on $u$. Euler's product for the
sine and its logarithmic derivative give $u=2\sum_{j\ge1}w_j$ and $v=\sum_{j\ge1}\log(1+w_j)$ with $w_j=b^2/(\pi^2j^2-b^2)$. Since $0\le w-\log(1+w)\le w^2/2$ for $w\ge0$, we get $0\le u-2v\le\sum w_j^2\le u^2/4$. From $3u=2r+(u-2v)$ and $u\le r$ it follows that
\[
 u\le \tfrac23r+r^2/12 .
\]
Now $a_k=(k+1)^{-1/2}\int_0^\infty xe^{-x}A(x)L_k^1(x)\dd x$. For $k\ge1$, Rodrigues' formula and integration by parts give
\[
 \int_0^\infty xe^{-x} L_k^1(x)\frac{x}{x+r}\dd x
 =-r\int_0^\infty e^{-x}\frac{x^{k+1}}{(x+r)^{k+1}}\dd x .
\]
This proves $a_k\le0$ by \eqref{stieltjes}. The initial interchange is absolutely integrable by the same representation with $|L_k^1|$. More explicitly,
\[
 |a_k|=\frac{1}{\pi\sqrt{k+1}}\int_0^\infty e^{-x}
      \int_0^\infty \left(\frac{x}{x+r}\right)^{k+1}
                        \frac{u}{\sqrt r}\dd r\dd x .
\]

For $k\ge2$, insert the bound on $u$ and integrate first in $r$ using $r=xs$. The two beta integrals give
\[
 |a_k|\le \frac{3\Gamma(k-1/2)}{8\,k!\sqrt{k+1}}
 \left(\frac23+\frac{15}{48(k-3/2)}\right).
\]
Indeed the term of order $r^{1/2}$ uses $\Gamma(5/2)\mathrm B(3/2,k-1/2)$, and the ratio for $r^{3/2}$ is $15/[4(k-3/2)]$. For $k\ge4$ this implies
\begin{equation}\label{tail}
 |a_k|\le k^{-2}\left(\tfrac14+\frac{15}{64(2k-3)}\right).
\end{equation}
Indeed $h_j\sqrt{j+1/4}$ increases to $1/\sqrt\pi$ by the ratio
of successive terms and Stirling's formula. Thus
\[
 \frac{k^2\Gamma(k-1/2)}{k!\sqrt{k+1}}
  =\frac{k\sqrt\pi\,h_{k-1}}{\sqrt{k+1}}
  \le\frac{k}{\sqrt{(k-3/4)(k+1)}}\le1
\]
for $k\ge 3$.
\end{proof}

\subsection{The singular weight}

\begin{proof}[Proof of Lemma~\ref{weight}]
By unitary invariance, take $Z$ as the first of a system of independent coordinates. Expand in a Gaussian orthonormal polynomial basis of the remaining coordinates. The weight pairs only identical outside basis elements. In the $Z$ coordinate it pairs only identical angular frequencies, of absolute value $\alpha$. The radial factors are $x^{\alpha/2}L_m^\alpha(x)$ and $x^{\alpha/2}L_{m+d}^\alpha(x)$, normalized by dividing by $\sqrt{(m+\alpha)!/m!}$ and its counterpart. Thus a uniform bound on each entry suffices by Cauchy--Schwarz, since for each outside polynomial and each signed angular frequency the pure degree fixes the radial index.

Consider the two mixtures obtained from \eqref{stieltjes}. All Laguerre entries for such weights are nonnegative. Indeed the generating function of the unnormalized integrals for a single exponential is
\[
 \sum_{m,n\ge0}u^m v^n \int_0^\infty x^\alpha e^{-(1+s)x}L_m^\alpha L_n^\alpha\dd x
 =\frac{\alpha!}{[1+s-s(u+v)+(s-1)uv]^{\alpha+1}} .
\]
The denominator inside the power is $(1+s)[(1-pu)(1-pv)-(1-p)^2uv]$ with $p=s/(1+s)$, so expansion gives the assertion. Integration against each mixing measure is justified by absolute integrability, since each mixture is bounded by $1/\sqrt{2x}$ and the factors are polynomials with Gaussian decay. Thus the entries for $1/t(x)$ lie between zero and those for $1/\sqrt{2x}$.

Use $L_m^\alpha=\sum_{l=0}^m h_{m-l} L_l^{\alpha-1/2}$ from the Laguerre generating function. For $n=m+d$ the normalized entry for $x^{-1/2}$ is
\[
 \sqrt{\frac{m!n!}{(m+\alpha)!(n+\alpha)!}}
 \sum_{l=0}^m h_{m-l}h_{n-l}\,\frac{\Gamma(l+\alpha+1/2)}{l!}
 \ \le\ h_d\,\frac{\Gamma(\alpha+1/2)}{\alpha!}.
\]
To obtain the inequality, use $h_{n-l}\le h_d$ and the convolution
\[
 \sum_{l=0}^m h_{m-l}\frac{\Gamma(l+\alpha+1/2)}{l!}
 =\Gamma(\alpha+1/2)\binom{m+\alpha}{\alpha},
\]
which follows by multiplying the series for $(1-u)^{-1/2}$ and
$(1-u)^{-\alpha-1/2}$. This calculation leaves the additional factor
$\sqrt{\binom{m+\alpha}{\alpha}/\binom{n+\alpha}{\alpha}}\le1$.
Since $\Gamma(\alpha+1/2)/\alpha!=\sqrt\pi\,h_\alpha$, division
by $\sqrt2$ proves the off-diagonal bound and the diagonal bound for
$\alpha\ge1$.

For $\alpha=0$, $m=n\ge1$, separate $l=m$ in the sum after writing $\Gamma(l+1/2)/l!=\sqrt\pi\,h_l$. Since $\sum_{l=0}^m h_lh_{m-l}=1$, the sum divided by $\sqrt\pi$ is bounded by $h_m+(1-h_m)/2\le3/4$. This suffices since $(3/4)\sqrt{\pi/2}<1$. Finally the constant entry for $1/t$ equals $\int_0^\infty e^{-t}\dd t=1$.
\end{proof}

\section{Limits, equality and stability}\label{sec:limit}

\begin{proof}[Proof of Theorem~\ref{main}]
Take complex zonotopes $K_j$ converging to $K$ and put $A_j K_j$ in
the normalization \eqref{frame}. For a normalized zonotope the support
function on the unit sphere lies between $1$ and $\sqrt n$, by
$|u_i^*y|\ge|u_i^*y|^2$ and Cauchy--Schwarz, respectively. The bodies
$K_j$ eventually lie between fixed positive multiples of the Euclidean
ball. Hence $A_j$ and $A_j^{-1}$ are bounded, and along a subsequence
$A_j$ converges to an invertible complex-linear map $A$.

The measures $\mu_j=\sum_i c_{j,i}\delta_{u_{j,i}}$ on the unit sphere
have mass $n$. After passage to a further subsequence they converge
weakly to a measure $\mu$ with
\begin{equation}\label{iso}
 \int uu^*\dd\mu(u)=I_n,\qquad h_{AK}(y)=\int |u^*y|\dd\mu(u).
\end{equation}
Since the volume product is continuous on origin-symmetric convex bodies
with nonempty interior, Proposition~\ref{quant} gives
\begin{equation}\label{limit}
 \delta(K)\ge\frac3{1000}D(\mu),\qquad
 D(\mu)=\iint |u^*v|^2(1-|u^*v|^2)\dd\mu(u)\dd\mu(v).
\end{equation}
Here the double integrals converge by continuity of the integrand
on the product of the two compact spheres.

If equality holds in \eqref{mahler}, the nonnegative integrand in
\eqref{limit} vanishes on the product of the supports of $\mu$.
Any two distinct complex lines represented in the support must be
orthogonal. By \eqref{iso} they span $\C^n$, and the total mass on
each is one. Thus $AK$ is a unitary image of $\D^n$. Conversely,
invariance of the product gives equality for every invertible
complex-linear image of $\D^n$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{stable}]
Work in the coordinates \eqref{iso}, absorbing $A$ into $K$, and
write $D=D(\mu)$. We select $n$ generators at once. On the $n$-fold
product of the unit sphere give $(v_1,\ldots,v_n)$ the density
\[
 \frac{|\det(v_1,\ldots,v_n)|^2}{n!}
\]
with respect to $\mu^{\otimes n}$. For this choice,
\begin{align}
 \E\sum_i f(v_i)&=\int f(u)\dd\mu(u),\notag\\
 \E\sum_{i\ne j}g(v_i,v_j)
 &=\iint g(u,v)(1-|u^*v|^2)\dd\mu(u)\dd\mu(v) \label{marg}
\end{align}
for bounded measurable $f,g$. Indeed the Gram determinant of $k$
vectors is the preceding Gram determinant times the squared distance
of the last vector from the span of its predecessors. Integrating in
that vector by \eqref{iso} multiplies the preceding determinant by
$n-k+1$, including the case of dependent predecessors when both
determinants vanish. Iteration gives the normalization and \eqref{marg}.
The case $n=1$ is immediate.

Put $P_v=vv^*$, $G=\sum_i P_{v_i}$, $s_i(u)=|v_i^*u|^2$ and
$B_0=\sum_i\int s_i(u)(1-s_i(u))\dd\mu(u)$. Then
\[
 \E\|G-I_n\|_{\HS}^2
   =\E\sum_{i\ne j}|v_i^*v_j|^2=D,\qquad
 \E B_0=D.
\]
For $Z=\sum_i\D v_i$, \eqref{iso} yields
$h_Z(y)=\int\sum_i s_i(u)|v_i^*y|\dd\mu(u)$. Since
$\|P_{v_i}-P_u\|_{\mathrm{op}}=\sqrt{1-s_i(u)}$ by restriction to their
span, we have
\[
 \big||v_i^*y|-|u^*y|\big|\le\|(P_{v_i}-P_u)y\|
                          \le\sqrt{1-s_i(u)}\,\|y\|.
\]
Also $\sum_i s_i(u)-1=u^*(G-I_n)u$. Thus
\begin{align*}
 |h_Z(y)-h_K(y)|
 &\le \|y\|\sum_i\int s_i(u)\sqrt{1-s_i(u)}\dd\mu(u)\\
 &\qquad+\int |u^*y|\,|u^*(G-I_n)u|\dd\mu(u)\\
 &\le \|y\|\bigl(\sqrt{nB_0}+\|G-I_n\|_{\HS}\bigr).
\end{align*}
The last line follows by Cauchy--Schwarz, using $\sum_i\int s_i\dd\mu=n$
and $\int\|(G-I_n)u\|^2\dd\mu(u)=\|G-I_n\|_{\HS}^2$.
The expression in parentheses has expectation at most
$(1+\sqrt n)\sqrt D$. Some linearly independent sample therefore
satisfies this bound simultaneously for all $y$. Since $\|y\|\le h_K(y)$,
\eqref{limit} gives the two inclusions for this $Z$. Returning to the
original coordinates proves the claim.
\end{proof}

\appendix
\section{Verification of the scalar estimates}\label{cert}

The supplementary file \texttt{verify\_zonoids.py} implements the
finite computations below. Run \texttt{python verify\_zonoids.py}
with Python 3.9 or later and assertions enabled. Only integer arithmetic
and the integer square root from the standard library are used.
The code takes no geometric data as input.

\subsection{The two Jacobian estimates}
For each map let $\ell_+(x),\ell_-(x)$ be the logarithms of the two entries in \eqref{eigs}, in the order displayed. Let $X,Y$ be independent exponential variables of mean one and $\sigma,\tau$ independent uniform signs independent of them. Write $V=\phi(\ell_\sigma(X)-\ell_\tau(Y))$. The contributions of this map to $C_0,C_1$ are respectively
\begin{equation}\label{pair}
 \E V,\qquad
 \E\big[V(1+(X-1)(Y-1)+\sigma\tau XY/2)\big].
\end{equation}
Indeed let $M,N$ be the half-sum and half-difference of $H(\ell_+),H(\ell_-)$. In polar coordinates $Y_F$ is $M I_2$ plus $N$ times the difference between the tangential and radial projections. Subtracting the squared norm $2\|\E M\|^2$ of the constant part from $\E\|Y_F\|_{\HS}^2$ gives $\E V$ by the variance identity. In degree two the orthonormal basis $X-1,X\cos(2\theta),X\sin(2\theta)$ gives squared norm
\[
 2\|\E[(X-1)M]\|^2+\|\E[XN]\|^2 .
\]
Expanding the squared distance in \eqref{pair} subtracts exactly these terms. This also holds with step functions in place of the two logarithms.

Use the variable $t$ with $x=t-\log(1+t)$, so $e^{-x}\dd x=te^{-t}\dd t$, and partition $[0,40]$ into intervals of length $1/1024$. Freeze the two logarithms at each midpoint, and at $40$ on the remaining half-line. All four logarithms have derivative in $t$ of absolute value at most one. Indeed $B^2=\int_0^1 e^{-sx}\dd s$ and $0\le x'\le1$, so $-x'/2\le(\log B)'\le0$. Also
\[
 A^{-2}=\int_0^1\frac{s}{1+st}\dd s,\qquad
 0\le(\log A)'\le\frac1{2(1+t)},\qquad A^2\le2(1+t).
\]
Here primes denote differentiation with respect to $t$. The middle estimate follows by logarithmic differentiation of the integral and $s/(1+st)\le1/(1+t)$ for $0\le s\le1$. The script additionally rounds each frozen logarithm within $10^{-12}$. Because $\phi(s)\le s^2/2$, the squared $L^2$ error in the direct sum of the two Hilbert-valued matrix fields is at most
\[
 2(1/2048+10^{-12})^2+
 2\int_{40}^\infty (t-40+10^{-12})^2 t e^{-t}\dd t <10^{-6}.
\]
Orthogonal projection cannot increase this error. Thus the square roots of $C_0,C_1$ change by less than $0.001$.

A label consists of a cell and a choice of sign. For each frozen label the three weights in \eqref{pair} are the cell integrals of $1,x-1,\sigma x$ against $e^{-x}\dd x/2$. Their tails are $e^{-x}/2,xe^{-x}/2,\sigma(x+1)e^{-x}/2$. For any one weight column, sort the labels in increasing order of frozen log value $y$. For weight $w$ at $y$, the increment of the ordered double sum is
\[
 2w\left[(y-1)\sum_{j<i}w_j-\sum_{j<i}w_j y_j+
 e^{-y}\sum_{j<i}w_j e^{y_j}\right].
\]
This computes the sum for the frozen logarithms, including ties. The interval comparisons verify that the two resulting square roots
exceed $\sqrt{0.296}+0.001$ and $\sqrt{0.063}+0.001$, respectively.
This proves the bounds on $C_0,C_1$ in \eqref{four}.

\subsection{The first three nonlinear coefficients}
Freeze $A$ on the same cells. Since $0\le A'\le1/\sqrt2$, the error in each coefficient is bounded by the $L^2(x e^{-x}\dd x)$ error of $A$, which is less than $0.00035$. Indeed its square is bounded by
\[
 \frac1{2\cdot2048^2}+\frac12\int_{40}^\infty(t-40)^2t^2e^{-t}\dd t.
\]
The tails of $xe^{-x}L_k^1(x)$ are $(1+x)e^{-x}$ for $k=0$ and $-x^2e^{-x}L_{k-1}^2(x)/k$ otherwise, by differentiation. These identities give the three frozen coefficients by taking differences
at cell endpoints and multiplying by the frozen value of $A/\sqrt{k+1}$.
The enclosures below, enlarged by $0.00035$ in either direction,
give the first three bounds of Lemma~\ref{coeff}.

\subsection{The two series}

Write $W_s^{(N)}$ for \eqref{Wdef} restricted to $k\le N$. For $N=500$,
the recurrence $h_0=1$, $h_k=(2k-1)h_{k-1}/(2k)$ gives
\[
 W_0^{(500)}<0.264,\qquad W_1^{(500)}<0.354 .
\]
We show that the omitted terms in either sum are less than $0.002$.
It suffices to consider $W_1$. By induction $h_j\le1/\sqrt{j+1}$.
Also $d_k\le0.30 k^{-3/2}$ for $k\ge4$, so
$\sum_{k\ge1}d_k<1$ by integrating from $3$ after the first three
terms. For $k>500$ we have $d_k\le0.26 k^{-3/2}$. The tail of the
single sum is therefore at most
\[
 \frac{0.26\cdot0.887}{500}+\frac{0.26^2}{4\cdot500^2}<0.00047.
\]
For the double sum split the inner summation at $k/2$. On the first
part $h_{k-l}\le\sqrt{2/k}$, and on the second part
$d_l\le0.30(2/k)^{3/2}$. Hence
\[
 \sum_{l<k} d_l h_{k-l}\le\sqrt{2/k}+\frac{1.2}{k},
\]
using $\sum_{1\le j\le k/2}j^{-1/2}\le2\sqrt{k/2}$. The omitted
double sum, including its prefactor, is at most
\[
 \frac{1.254\cdot0.26}{500}\left(\sqrt2+\frac{1.2}{\sqrt{500}}\right)
 <0.00096.
\]
This proves the bounds on $W_0,W_1$ in \eqref{four}.

\subsection{Interval arithmetic and reproducibility}

The table gives outward-rounded enclosures for the finite computations.
A tilde indicates the use of the preceding step functions. The comparisons
in the code use the full intervals before rounding for display.
\begin{center}
\begin{tabular}{c@{\qquad}r@{\quad}r}
\hline
Quantity & Lower endpoint & Upper endpoint\\
\hline
$\widetilde C_0$ & $0.2978271792$ & $0.2978271793$\\
$\widetilde C_1$ & $0.0641782236$ & $0.0641782237$\\
$\widetilde a_1$ & $-0.3853139525$ & $-0.3853139524$\\
$\widetilde a_2$ & $-0.0695635344$ & $-0.0695635343$\\
$\widetilde a_3$ & $-0.0290419591$ & $-0.0290419590$\\
$W_0^{(500)}$ & $0.2633292403$ & $0.2633292404$\\
$W_1^{(500)}$ & $0.3536270683$ & $0.3536270684$\\
\hline
\end{tabular}
\end{center}

All endpoints are integers in units of $10^{-52}$. Products,
quotients and square roots are rounded outwards. For $\log x$ we
use $256\operatorname{arctanh} z$ with
$z=(x^{1/128}-1)/(x^{1/128}+1)$, computed using seven square roots.
The verifier checks $|z|\le1/32$. For the exponential it checks
$|x/1024|\le1/16$ and uses ten squarings after evaluating the Taylor
polynomial at $x/1024$. The degrees for the inverse hyperbolic tangent
and exponential are $35$ and $24$, respectively. Before multiplication
by $256$ or repeated squaring, the corresponding remainders are bounded by
\[
 \frac{32^{-37}}{37(1-32^{-2})}<10^{-52},\qquad
 \frac{2\cdot16^{-25}}{25!}<10^{-52}.
\]
The code therefore enlarges each polynomial enclosure by one endpoint
unit on either side before rescaling. For sorting in \eqref{pair} each
frozen logarithm is chosen as a single grid point in an interval
of verified width less than $10^{-12}$.

\section*{Use of artificial intelligence}
OpenAI's ChatGPT was used to develop the mathematical arguments,
write the verification program and prepare the manuscript.

\end{document}